\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Cl}{\mathcal C}
\newcommand{\prim}{\mathrm{prim}}
\newcommand{\R}{\mathbb R}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\HH}{\mathcal H}
\newcommand{\SSS}{\mathcal S}
\newtheorem{proposition}[theorem]{Proposition}
\title{The Generalized Tadpole Conjecture of Grimm and Monnee:\\
Sharp Bounds and Counterexamples}
\author{Christopher D. Long}
\date{16 December 2026}
\hypersetup{pdftitle={The Generalized Tadpole Conjecture of Grimm and Monnee: Sharp Bounds and Counterexamples},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Grimm and Monnee's Conjecture~3 asks when a bound on the square of an integral Hodge class rules out isolated components of the Hodge locus. We determine the optimal dimension threshold over all polarized integral variations with prescribed Hodge numbers of weight $2k$. Put $a=h^{k+1,k-1}$ and $b=h^{k,k}$. For $b\ge2$ the largest possible base dimension for an isolated Hodge pair is $a$. For $b=1$ it is $\min(a,1)$, and for $b=0$ there are no nonzero Hodge classes. Every positive threshold is attained at square one with a unimodular lattice. Thus constants uniform at fixed weight cannot suffice. We also construct weight-four examples with a varying top line and a separate family of smooth projective fourfolds with isolated primitive classes of square eight. The case of Calabi--Yau fourfold families remains open. For each fixed variation we give a polynomial bound on the number of connected components of the self-dual locus.
\end{abstract}

\section{The optimal threshold}\label{sec:intro}
How many parameters can a single integral Hodge class of square one constrain? In a general polarized variation the answer can be arbitrarily large, even in weight four. The controlling Hodge number is usually the one next to the middle. There is an exception when the middle Hodge space is a line.

Let $V$ be a polarized integral variation of Hodge structure of even weight $2k\ge2$ on a smooth connected complex quasi-projective variety $M$ of dimension $m$. Write $V_\Z$ for its lattice local system and $Q$ for its integral polarization. We use the sign convention of~\cite[(3.15)--(3.16)]{GM}, so $Q(x,C_zx)>0$ for real $x\ne0$, where the Weil operator $C_z$ acts by $i^{p-q}$ on $V^{p,q}_z$. For integers $L\ge1$ put
\begin{equation}\label{eq:locus}
 \HH_L(V)=\{(z,v):z\in M,\ v\in V_{\Z,z}\cap V^{k,k}_z,\ Q(v,v)\le L\}.
\end{equation}
We work in the total space of the flat bundle. In a local flat marking, the lattice is discrete. Thus the germ at a pair is the Hodge locus germ of the single flat vector $v$. It is analytic, given by $v\bmod F^k=0$ since $v$ is real. We call the pair \emph{isolated} if this germ is zero-dimensional. Such a pair is a singleton connected component, and conversely any zero-dimensional connected component is of this form. This condition does not require $z$ to be isolated in the locus of all extra Hodge tensors.

Grimm and Monnee~\cite[Conjecture~3, (4.7)--(4.8)]{GM} ask that every connected component of~\eqref{eq:locus} have positive dimension when
\begin{equation}\label{eq:gm}
                m>C_1\qquad\text{and}\qquad m>C_2 L .
\end{equation}
The constants are to be independent of $L$ and $m$, with dependence on other data of the variation allowed. Weight is one example. For families of Calabi--Yau fourfolds the authors additionally expect $C_2$ to be of order one. We specify which variations share the same constants.

For a collection $\Cl$ of variations, define
\[
 T(\Cl)=\sup\left\{\frac{m}{Q(v,v)}:
 V\in\Cl,\ (z,v)\text{ an isolated Hodge pair for }V,\ v\ne0\right\},
\]
with value zero for the empty set of ratios. There exist positive constants in~\eqref{eq:gm} working uniformly on $\Cl$ for all $L$ if and only if $T(\Cl)$ is finite. Indeed at an isolated nonzero pair apply the contrapositive with $L=Q(v,v)\ge1$ to get $T(\Cl)\le\max(C_1,C_2)$. Conversely, one may take $C_1=1$ and $C_2=\max(1,T(\Cl))$ if the supremum is finite. The zero vector gives the entire base locally and is harmless.

\begin{theorem}\label{th:threshold}
Fix a symmetric array of effective Hodge numbers $h=(h^{p,2k-p})_{0\le p\le2k}$. Let $\Cl_h$ consist of all polarized integral variations with these Hodge numbers. Write $a=h^{k+1,k-1}$ and $b=h^{k,k}$. Then
\begin{equation}\label{eq:threshold}
 T(\Cl_h)=t(h)=
 \begin{cases}
 0 & b=0,\\
 \min(a,1) & b=1,\\
 a & b\ge2 .
 \end{cases}
\end{equation}
Every isolated Hodge pair has $m\le t(h)$. Whenever $t(h)>0$, there is a reduced isolated pair with $m=t(h)$ and $Q(v,v)=1$ on a unimodular lattice. Consequently prescribed positive constants $C_1,C_2$ work on $\Cl_h$ exactly when $\max(C_1,C_2)\ge t(h)$.
\end{theorem}

In particular, for any set of Hodge arrays, uniform constants on the union of their full classes exist precisely when $t(h)$ is bounded on that set. Already the arrays
\[
                        (1,n,2,n,1)
\]
rule out constants depending only on weight and the Hodge numbers outside the adjacent conjugate pair. Here the top line is constant. In Theorem~\ref{th:main} we obtain a varying top line with an isomorphism on the top infinitesimal period map, allowing $h^{2,2}$ to grow. Theorem~\ref{th:geom} uses the primitive cohomology of smooth projective fourfolds and its cup product. Section~\ref{sec:cy} discusses the additional geometric restrictions for Calabi--Yau fourfolds. Section~\ref{sec:self} treats a related counting problem from Conjecture~2.

\paragraph{The formulation of the conjecture.}
In the \href{https://arxiv.org/pdf/2311.09295v1#page=28}{first version} of~\cite{GM}, (4.8) used one $O(1)$ factor and phrased the conclusion in terms of a complement. The \href{https://arxiv.org/pdf/2311.09295v2#page=28}{second version} introduced the component condition and the qualification on the two constants. These persist in the journal article and in Monnee's thesis~\cite[Conjecture~5.3.3]{Thesis}. Monnee~\cite[PDF pp.~54--56]{Talk} describes the extension beyond Calabi--Yau geometry. The original physical question~\cite[\S1.1]{Bena} concerns charge as the number of moduli grows. Theorem~\ref{th:threshold} separates two possible uniformity statements without assuming a unique interpretation of the unspecified data.

\section{Local bounds and examples of square one}\label{sec:proof}
\begin{lemma}\label{lem:local}
A local Hodge locus for a single real flat class has codimension at most $a$ on each component. When $b=1$, an isolated pair requires $m\le1$.
\end{lemma}
\begin{proof}
The first assertion is the usual Hodge locus bound, cf.~\cite[Lemma~3.1]{Voisin}. We include the argument for the reduced germ to address possible singular points. In a holomorphic frame adapted to the filtration write $f$ for the $a$ components of the flat section in the block of degree $k-1$ and $g$ for the components in all lower blocks. The equations are $f=g=0$. Flatness and Griffiths transversality give
\[
                           dg=A f+B g
\]
for matrices of holomorphic one-forms, since differentiating a frame vector in $F^k$ cannot reach a lower block than degree $k-1$. On any analytic arc through the given Hodge point in $f=0$, the induced homogeneous linear differential equation with zero initial value forces $g=0$. If a component of $f=0$ were not contained in $g=0$, slicing it down to a curve through the point and normalizing would give a contrary arc. Hence $f=0$ cuts out the same reduced germ. The bound follows from the number of equations.

Now let $b=1$. In a flat marking consider the holomorphic Grassmannian map $z\mapsto F_z=F^{k+1}_z$. We have $F^\perp=F^k$ and $F^\perp/F$ is a nondegenerate line. For a local holomorphic frame $s_i$ of $F$ write $ds_i\equiv u\alpha_i\bmod F$ by transversality, where $u$ lifts a generator of this line. Since $Q(s_i,ds_j)=0$, exterior differentiation yields
\[
               0=Q(ds_i\wedge ds_j)=Q(u,u)\,\alpha_i\wedge\alpha_j .
\]
Thus the differential of the Grassmannian map has rank at most one everywhere. This is an instance of the integrability constraint on horizontal maps~\cite[\S2]{CKT}.

The fiber of this map through the given point lies in the Hodge locus, since $v\perp F_z$ suffices by reality. A holomorphic map germ with an isolated fiber on a smooth $m$-fold has generic rank $m$. Indeed, choose a small closed ball with no point of that fiber on its boundary. Nearby fibers miss the boundary as well, so their intersections with the ball are compact analytic subsets of a coordinate domain and hence finite. At a point of maximal rank sufficiently near the center the constant rank theorem now gives the assertion. Thus $m\le1$, even at a critical point of the Grassmannian map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:threshold}]
When $b=0$ only the zero class occurs. Otherwise Lemma~\ref{lem:local} gives the upper bounds. We construct the examples on Hermitian symmetric domains. We take torsion-free arithmetic subgroups preserving the indicated lattices and the chosen connected component, for instance by imposing a principal level-three condition on an integral matrix representation. The quotients are smooth quasi-projective by Baily--Borel~\cite{BB}. Each equivariant filtration below descends with the flat lattice. Isolation and reducedness are local, so they can be checked on the domain.

\paragraph{One middle dimension.}
For $b=1$ and $a\ge1$, start in weight two with $\Z^3$ and $Q=\operatorname{diag}(1,-1,-1)$. Take one component of the domain of isotropic lines $F^2$ with $Q(u,\bar u)<0$ on a generator. This is an upper half-plane for $\mathrm{SO}(1,2)$. Set $F^1=(F^2)^\perp$. The signs give polarization, and differentiating isotropy gives horizontality. The first basis vector has square one. Its orthogonal plane meets the projective conic in two simple points $[0:1:\pm i]$, one in each component. This gives a reduced isolated pair.

\paragraph{At least two middle dimensions.}
For $b\ge2$ and $a\ge1$ take $n=a$, $K=\Q(i)$ and $U=K^{n+1}$ with basis $e_0,\ldots,e_n$. Let $h_U$ be the Hermitian form with matrix $\operatorname{diag}(1,-1,\ldots,-1)$, linear in the first argument. On $\Z[i]^{n+1}$ the form $Q=\operatorname{Re}h_U$ is integral unimodular. In one complex embedding write $U_+=\C^{n+1}$ and let $B$ be the ball of positive lines $\ell\subset U_+$. Put $W=\ell^\perp$ for the Hermitian form and $o=\C e_0$. In the complexification $U_+\oplus\overline{U_+}$ set
\[
 V^{2,0}=\overline W,\qquad V^{1,1}=\ell\oplus\overline\ell,\qquad V^{0,2}=W .
\]
The two summands pair perfectly under $Q$ and are individually isotropic. The space $\overline W$ is the annihilator of $\ell$, so varies holomorphically. The bundle $F^1=\ell\oplus\overline{U_+}$ is holomorphic and contains the constant summand in which $F^2$ varies. This proves horizontality. The signs of $h_U$ on $\ell$ and $W$ give positivity and the construction is equivariant for $\mathrm{SU}(h_U)$. The square-one vector $e_0$ is Hodge precisely at $o$. In the coordinates $\ell=\C(e_0+\sum_{j=1}^n z_j e_j)$, membership of $e_0$ in $\ell$ gives the equations $z_1=\cdots=z_n=0$, with independent differentials.

\paragraph{Completion of the array.}
Shift both indices of the chosen block by $k-1$, preserving the Weil operator. Take an orthogonal direct sum with constant integral Hodge structures. Each missing conjugate pair of types $(p,2k-p)$ and $(2k-p,p)$, $p>k$, is supplied by a copy of $\Z^2$ with form $(-1)^{p-k}I_2$ and conjugate lines generated by $(1,\pm i)$. Supply any missing middle dimensions by positive unit lines. These operations preserve unimodularity and the Hodge equations of the chosen class. Hence a positive $t(h)$ is attained at square one. The upper bound on $m$ proves sufficiency of $\max(C_1,C_2)\ge t(h)$ for $L\ge1$, and these examples prove necessity.
\end{proof}

\section{A varying top line in weight four}
The preceding completion can leave the top period line fixed. We now arrange that it detects every tangent direction. The construction uses the symmetric powers and shifts familiar from Hermitian variations of Calabi--Yau type~\cite[Theorem~2.22]{FL}. We specify the integral structure separately.
\begin{theorem}\label{th:main}
For every $n\ge 2$ there is an integral polarized variation of weight four over a smooth quasi-projective $n$-fold with
\[
 h^{4,0}=1,\qquad h^{3,1}=n,\qquad h^{2,2}=n(n+1).
\]
The top infinitesimal period map $T_M\to\operatorname{Hom}(V^{4,0},V^{3,1})$ is an isomorphism everywhere. The lattice is unimodular. An integral class of square one gives a reduced isolated point of $\HH_1(V)$. The pair is also isolated for self-duality. For $n\equiv3,6\pmod8$ an even unimodular version exists with square two.
\end{theorem}

\begin{proof}
Use the notation $K,U,h_U,B,\ell,W,o$ of Section~\ref{sec:proof}, now for any $n\ge2$.
Take $S=\Sym^2_K U$ realized by symmetric tensors, with Hermitian form $H$ induced by $h_U\otimes h_U$. Use the underlying rational space and $Q=\operatorname{Re}H$. On the first complex summand $S_+=\Sym^2 U_+$ put
\[
 \begin{array}{c|ccc}
  \text{type}&(4,0)&(3,1)&(2,2)\\ \hline
  \text{space}&\ell^2&\ell W&\Sym^2 W .
 \end{array}
\]
Give $\overline{S_+}$ the conjugate types. Here $\ell W$ denotes the symmetrized product. The first summand has filtration $\ell^2\subset\ell U_+\subset S_+$, and the filtration on the second is given by annihilators under $Q$. Hence both filtrations are holomorphic. Differentiation of a product lowers the number of factors from $\ell$ by at most one, proving horizontality on the first summand and therefore on its dual. The signs of $H$ on the three displayed spaces are $+,-,+$, precisely the signs of $C$. Orthogonality and conjugation give the polarization and the claimed Hodge numbers. Differentiating $\ell^2$ gives the asserted isomorphism, since the derivative sends a displacement $w\in W$ of a generator $u$ of $\ell$ to $u\otimes w+w\otimes u$.

Choose nonzero rational $c_j$ with $\sum_{j=1}^n c_j^2=1$. For $n=2$ use $(3/5,4/5)$, and for $n\ge3$ use $(2,\ldots,2,n-2)/n$. Define
\[
                    v=\sum_{j=1}^n c_j e_j\otimes e_j .
\]
Then $Q(v,v)=1$. A rational vector has conjugate components, so $v$ is Hodge exactly when its first component belongs to $\Sym^2 W$. Contract one slot with $h_U(-,u)$ for $u=e_0+\sum z_j e_j$. The kernel on symmetric tensors is $\Sym^2 W$, and the contraction equals
\[
                         -\sum_{j=1}^n c_j\overline{z_j}e_j .
\]
Equivalently, use the holomorphic equations $Q(v,u\otimes e_j+e_j\otimes u)=0$ for $0\le j\le n$, since these symmetrized products span $F^3$. For $j\ge1$ their left sides are nonzero constant multiples of $c_j z_j$. Thus the zero is reduced and isolated.

It remains to specify the integral structure. The Gaussian span $\Lambda_0$ of
\[
 e_j\otimes e_j,\qquad
 (e_j\otimes e_l+e_l\otimes e_j)/(1+i)\quad(j<l)
\]
has diagonal Hermitian matrix with entries $\pm1$, so $Q$ is integral unimodular on it. The $H$-unitary reflection
\[
 R(x)=x-2\frac{H(x,d)}{H(d,d)}d,\qquad d=e_1\otimes e_1-v ,
\]
is defined over $K$ and carries $e_1\otimes e_1$ to $v$ since $c_1$ is real and less than one. Take $\Lambda=R\Lambda_0$. This preserves unimodularity and makes $v$ integral and indivisible.

The lattice is commensurable with the symmetric tensor lattice generated over $\Z[i]$ by the diagonal tensors and the unscaled symmetric sums. The latter is stable under $\mathrm{SU}(h_U,\Z[i])$. Denote it by $A$. Then $d_0 A\subset\Lambda\subset d_0^{-1}A$ for some positive integer $d_0$. The kernel of the action on $d_0^{-1}A/d_0 A$ preserves $\Lambda$ and has finite index. Intersect with a torsion-free congruence subgroup to obtain $\Gamma$. Equivariance gives the required integral variation on $\Gamma\backslash B$. A small neighborhood of $o$ maps isomorphically to a chart. Discreteness in the flat fiber makes the isolated pair a singleton connected component.

\paragraph{Even lattices.}
For $n\equiv3,6\pmod8$ we can instead take an even unimodular lattice and square two. In the diagonal $\Z$-basis of $\Lambda$ obtained by reflecting the Gaussian basis and its $i$-multiples, the signature is $(p,q)=(n(n+1)+2,2n)$. Take the index-two sublattice of vectors of even coordinate sum and adjoin the vector with every coordinate $1/2$. It pairs integrally with the sublattice and has square $(p-q)/4\in2\Z$. Twice the added vector belongs to the index-two sublattice since $p+q$ is even. The resulting lattice is therefore even and unimodular, and a finite-index subgroup preserves it by the same commensurability argument. It contains $(1+i)v$, the sum of two positive basis vectors. This class has square two and the same Hodge equations up to a nonzero scalar on each complex summand.

\paragraph{Isolation for self-duality.}
In the first summand the self-duality condition allows a component in $\ell^2$ in addition to $\Sym^2 W$. Equivalently the contraction computed above must lie in $\ell$. Its $e_0$ coordinate is zero, so this still forces all $z_j=0$. The same pair is therefore isolated for self-duality, and the argument also applies to $(1+i)v$.
\end{proof}

The rational reflection moves the integral lattice while leaving the period map unchanged. The assertion concerns existence among integral variations. For a geometric family the lattice in cohomology is prescribed.

\section{A geometric example with the cup product}
\begin{theorem}\label{th:geom}
For every $g\ge 2$ there is a smooth projective family of fourfolds over a smooth quasi-projective base of dimension $g$ whose primitive fourth cohomology has $h^{3,1}_{\prim}=g$ and a reduced isolated Hodge pair of square eight. The class is indivisible in integral cohomology. Here $h^{4,0}=0$.
\end{theorem}
\begin{proof}
Fix a complex elliptic curve $E$ and a double covering $f:C\to E$ branched at $2g-2$ distinct points. Such a covering is obtained by taking a square root of the branch line bundle, possible by surjectivity of multiplication by two on $\operatorname{Pic}^0 E$. Riemann--Hurwitz gives genus $g$. Only the central curve is equipped with $f$. To vary it algebraically, embed $C$ by a complete linear series of degree at least $2g+1$ in $\PP^s$. The restricted Euler sequence gives $H^1(T_{\PP^s}|_C)=0$ by nonspeciality. The normal sequence then gives
\[
 H^1(N_{C/\PP^s})=0,\qquad H^0(N_{C/\PP^s})\twoheadrightarrow H^1(T_C).
\]
The Hilbert scheme is smooth here with tangent space $H^0(N_{C/\PP^s})$~\cite[Theorem~1.1]{Hart}. The displayed boundary map is the Kodaira--Spencer map, since local lifts of a normal displacement differ by tangent fields representing the deformation. Restrict to an open neighborhood parametrizing smooth connected curves and keep $E$ fixed.

On $C\times E$ put $A=C\times\{\mathrm{pt}\}$ and $B=\{\mathrm{pt}\}\times E$. The mixed K\"unneth component of the graph is
\[
          \alpha=[\Gamma_f]-A-2B\in H^1(C,\Z)\otimes H^1(E,\Z).
\]
Indeed the graph intersects $A,B$ in degrees $2,1$. Its normal bundle is $f^*T_E$, of degree zero, so $\alpha^2=-4$. Pulling back a class from $E$, multiplying by the graph class and pushing forward to $C$ gives the map $f^*:H^1(E,\Z)\to H^1(C,\Z)$. Only $\alpha$ contributes in degree one. It is indivisible, since divisibility by $m>1$ would imply $m^2\mid 2$ by pairing the images of a symplectic basis.

Continue $\alpha$ as a local flat section. It remains Hodge if and only if the corresponding real map preserves $F^1$ on complexification. For $0\ne\eta\in H^0(E,K_E)$ put $\omega=f^*\eta$. The derivative of the condition is
\[
     H^1(C,T_C)\longrightarrow H^1(C,\mathcal O_C),
                   \qquad \xi\longmapsto \xi\mathbin{\lrcorner}\omega
\]
up to sign, by the infinitesimal period map of a curve~\cite[Theorem 5.1]{Land}. Its Serre dual is multiplication by $\omega$ from $H^0(K_C)$ to $H^0(2K_C)$, which is injective. After composition with the Kodaira--Spencer map we still have a surjection onto a $g$-dimensional space. Take an algebraic slice tangent to a complement of this composite kernel. Indeed independent local parameters on an affine neighborhood can be chosen with prescribed independent differentials, and one can shrink the resulting slice to its smooth locus. On the resulting smooth connected slice the image of the flat continuation of $\omega$ in $H^1(C_t,\C)/F^1_t$ is a holomorphic section of rank $g$ with invertible differential at the central point. This is the $(0,2)$ equation for $\alpha$, after contraction with $\eta$, so the Hodge zero is simple.

Form the fourfolds $C_t\times E\times\PP^1\times\PP^1$. For the ruling classes $a,b$ of the last two factors set $\beta=a-b$ and take $v=\alpha\otimes\beta$. This class is primitive for a product polarization with equal degrees on the two projective lines. In fact the flat continuation of $\alpha$ is killed by the product polarization on $C_t\times E$ by degree on each curve, and $(a+b)\beta=0$. Projection onto the coefficient of $a$ in this integral K\"unneth summand recovers $\alpha$, so $v$ is indivisible. We obtain
\[
                         v^2=(-4)(-2)=8 .
\]
Since $\beta$ is constant and of type $(1,1)$, the Hodge condition is unchanged, including its differential. In the primitive local system the resulting pair is therefore reduced and isolated. K\"unneth gives $h^{3,1}=2g$ and $h^{2,0}=g$, hence the primitive $(3,1)$ dimension is $g$ by hard Lefschetz.
\end{proof}

\section{What changes for Calabi--Yau fourfolds?}\label{sec:cy}
Suppose $X$ is a smooth projective fourfold with trivial canonical bundle and $h^{p,0}=0$ for $0<p<4$. We use the primitive middle variation for a fixed polarization. Deformations are unobstructed~\cite[Corollary~6.5]{IM}, and the polarization extends locally since $H^2(\mathcal O_X)=H^1(\mathcal O_X)=0$. On a full local deformation space the infinitesimal variation of the top line is given by contraction with a volume form $\Omega$. Thus
\[
 T_0M=H^1(X,T_X)\ \xrightarrow[\sim]{\,\lrcorner\,\Omega\,}\
 H^1(X,\Omega_X^3)=H^{3,1}(X),\qquad m=h^{3,1}(X).
\]
All of $H^{3,1}$ is primitive since $H^{2,0}=0$. Taking $C_1=h^{3,1}$ makes the first inequality of~\eqref{eq:gm} impossible here. The relevant question is a uniform lower bound on the square of an isolating class as the number of moduli increases.

\begin{proposition}\label{pr:critical}
Let $v$ be a primitive integral $(2,2)$ class at $0$. In full local deformation coordinates let $\Omega(z)$ be a holomorphic generator of the top line and put $W(z)=Q(v,\Omega(z))$ using flat transport. The reduced Hodge germ is the reduced critical locus of $W$. If the complex Hessian at $0$ is invertible, then the Hodge pair is reduced and isolated and the self-dual pair is also isolated.
\end{proposition}
\begin{proof}
After shrinking, $\Omega,\partial_1\Omega,\ldots,\partial_m\Omega$ span $F^3$ by the isomorphism above. Orthogonality to $F^3$ gives $W=dW=0$. On each branch of the critical locus through $0$, the function $W$ is constant, as one sees by restricting to its smooth part, and $W(0)=0$. This proves the assertion for reduced germs.

For a real primitive vector, self-duality is orthogonality to $H^{3,1}$ and its conjugate. Choose smooth functions $b_j$ such that $\partial_j\Omega-b_j\Omega$ span $H^{3,1}$. The equations are $\partial_jW-b_jW=0$. At the Hodge point their real differential is the complex Hessian viewed over $\R$, since $W=dW=0$. Apply the real inverse function theorem for self-duality and the holomorphic inverse function theorem to $dW$ for reduced Hodge isolation.
\end{proof}

An isolated critical point may have singular Hessian. In such a case the critical locus criterion still applies to Hodge isolation. For a subfamily one must pull back the full Hodge equations. Differentiating the restricted function alone can lose equations in directions normal to the subfamily.

\paragraph{The Fermat sextic.}
Let $X=\{\sum_{i=0}^5 x_i^6=0\}\subset\PP^5$. Braun and Valandro~\cite[\S5.4, (5.16)--(5.18)]{BV} report a primitive flux $G$ of full Hessian rank $426$ with $Q(G,G)/2=775/4$. Doubling their half-integral class gives an integral vector of square $1550$. Braun, Fortin, Lopez Garcia and Villaflor Loyola~\cite[\S7]{BF} report a smaller charge $587/4$ for a flux with the physical quantization condition. These charges use the shifted law $G+c_2(X)/2\in H^4(X,\Z)$ in the normalization of~\cite[(1.5)]{BF}. We use integral classes in~\eqref{eq:locus}.

We give a direct proof of existence that does not use these numerical searches. Write
\[
 R=\C[x_0,\ldots,x_5]/(x_0^5,\ldots,x_5^5).
\]
Use an affine slice of sextic equations obtained by adding the degree-six monomials of $R$ with independent coefficients to the Fermat polynomial. There are $\binom{11}{5}-36=426$ such monomials. By the residue description~\cite{Griffiths,BF}, $H^{4-j,j}_{\prim}$ identifies with $R_{6j}$ at the Fermat point, and differentiation of the top residue gives the isomorphism from slice directions to $H^{3,1}$. The proof of Proposition~\ref{pr:critical} therefore applies on this slice.

Under the residue isomorphism, a complex class in $H^{2,2}_{\prim}$ corresponds to $P\in R_{12}$. The bilinear form given by the Hessian is, up to a nonzero scalar,
\[
        (A,B)\longmapsto [x_0^4\cdots x_5^4]\,PAB,\qquad A,B\in R_6 .
\]
Indeed differentiating the residue twice puts $AB$ over the third power of the equation, and the residue pairing extracts the socle coefficient~\cite[(2.6), (2.21)--(2.23)]{BF}. For $P=(x_0+\cdots+x_5)^{12}$ multiplication $R_6\to R_{18}$ is an isomorphism by hard Lefschetz on $(\PP^4)^6$, identifying $R_j$ with cohomology in degree $2j$. The pairing of $R_{18}$ with $R_6$ is perfect by complementary monomials.

Finally, $H^{2,2}_{\prim}$ is defined over $\Q$ on this fiber. The diagonal automorphisms $(\mu_6)^6/\mu_6$ act on rational cohomology, and the residue for $x^\beta$ is an eigenvector with character $(\beta_i+1)_i$ modulo six. These characters are distinct. The nontrivial automorphism of $\Q(\zeta_6)$ replaces $\beta$ by $(4-\beta_i)_i$, preserving degree twelve. Thus the sum of the degree-twelve character projectors is rational. The rational classes are Zariski dense in this complex space. The nonvanishing determinant condition therefore holds for some rational class. Clearing denominators and dividing by the content gives an indivisible integral class retaining full rank.

\paragraph{Scope of the examples.}
This gives an isolated pair in a Calabi--Yau family of fixed base dimension $426$. An unbounded ratio $m/Q(v,v)$ would require unbounded $m$, since the square is a positive integer. Theorem~\ref{th:main} realizes the top infinitesimal isomorphism abstractly, and Theorem~\ref{th:geom} uses genuine cup products but has $h^{4,0}=0$. Neither settles the uniform problem for Calabi--Yau fourfolds. Moreover the physical tadpole includes a charge budget, absent from the question about all $L$ in~\eqref{eq:gm}.

\section{Self-dual classes in a fixed variation}\label{sec:self}
Grimm and Monnee~\cite[Conjecture~2, (4.4)]{GM} ask for sharp o-minimal definability with polynomial degree in $L$ and format $O(h^{3,1})$. There is a quantitative result for connected components that uses ordinary o-minimality. For an even-weight variation as in Section~\ref{sec:intro} let
\[
 \SSS_L(V)=\{(z,v):z\in M,\ v\in V_{\Z,z},\ C_zv=v,\ Q(v,v)\le L\}.
\]
Here we fix the variation, including its base. Write $N$ for its rank and $r$ for the Witt index of $Q$ over $\Q$, the dimension of a maximal rational totally isotropic subspace.
\begin{theorem}\label{th:count}
The number of connected components satisfies
\[
                 b_0(\SSS_L(V))\ll_V L^{N/2}(1+\log L)^r .
\]
On finitely many fixed flat charts covering the base, the coordinates of the participating vectors in fixed integral bases are $O_V(L)$.
\end{theorem}
\begin{proof}
Bakker, Grimm, Schnell and Tsimerman~\cite[Theorem~1.1]{BGST} prove finiteness of the component count at fixed norm. We estimate the number of different integral vectors needed on their charts. The local results of~\cite[Theorem~1.5 and \S4]{BKT} and~\cite[proof of Proposition~5.1]{BGST} give a finite cover of $M$ by simply connected sectors with flat integral markings.
On each sector the map to Weil operators is definable in $\R_{\mathrm{an},\exp}$ and its image is covered by the projections of finitely many orthogonal Siegel sets, allowing fixed rational translates.

More explicitly, take a smooth compactification with normal crossings boundary. On smaller coordinate polydisks one uses bounded intervals of argument in the punctured coordinates, splitting them into overlapping intervals of length less than $2\pi$. Quasi-unipotent monodromy can be made unipotent by fixed power maps in these coordinates. On sectors these maps have finitely many definable inverse branches. The bounded real parts and lower bounds on the imaginary parts in the resulting logarithmic coordinates are precisely the strip conditions of the local theorem. The unpunctured coordinates range in smaller disks as in~\cite[\S5.4]{BGST}. The remaining compact region needs only finitely many relatively compact charts. A fixed rational translate can be absorbed by replacing the marked lattice by a commensurable one.

\paragraph{Coordinates on a Siegel set.}
Fix a reference Weil operator $C_0$. A point in the symmetric space is $g C_0 g^{-1}$ with $g$ in the real orthogonal group. Choose a rational Witt basis in the order
\[
             e_1,\ldots,e_r,\quad U_0,\quad f_r,\ldots,f_1 ,
\]
adapted to the rational isotropic flag of the minimal parabolic, with $Q(e_i,f_j)=\delta_{ij}$, $Q(e_i,e_j)=Q(f_i,f_j)=0$ and $U_0$ a basis of the orthogonal complement of the hyperbolic planes.

We claim that in one of finitely many such bases every participating vector can be written
\begin{equation}\label{eq:witt}
 v=P\big(a_1 t_1,\ldots,a_r t_r,\ w,\ a_r^{-1}t_r,\ldots,a_1^{-1}t_1\big)^t,
 \qquad |t_i|,\ \|w\|\ll\sqrt L .
\end{equation}
Here $P$ and $P^{-1}$ are uniformly bounded and upper block triangular with a separate one-dimensional block for each hyperbolic coordinate. We suppress the central block when $N=2r$. For $r>0$ we may assume $a_i\gg a_{i+1}$ and $a_r\gg 1$, with all $a_i>0$.

Indeed, modulo the stabilizer of $C_0$, the Siegel representative is a bounded parabolic factor with bounded inverse times a split torus element. In the real adapted basis of~\cite[\S\S3.5--3.7]{BGST}, Gram--Schmidt along the flag for $Q(-,C_0-)$ gives vectors $u_i$ paired with $C_0u_i$. The torus scales these by $a_i,a_i^{-1}$ and fixes the remaining block. Here we have absorbed any rational translate into the marking. Since $C_zv=v$, the vector $g^{-1}v$ is fixed by $C_0$ and has $Q(-,C_0-)$-norm at most $\sqrt L$. Its coordinates on the two sides of each pair are equal. The change from the real adapted basis to the rational Witt basis preserves the flag and its orthogonal complements, so it can be included in $P$. This proves~\eqref{eq:witt}.

For $N>2r$ the bounds on the $a_i$ are the simple-root inequalities. In the split case $N=2r$, $r\ge2$, the last two inequalities are $a_{r-1}/a_r\gg1$ and $a_{r-1}a_r\gg1$. If $a_r<1$, interchange the last hyperbolic pair in both bases and invert $a_r$. Upper triangularity is preserved because on the central two-dimensional hyperbolic quotient an isometry preserving one isotropic line preserves the other as well. For a single split plane choose the order in the same way. If $r=0$, only the bounded middle block occurs.

\paragraph{Counting the integral vectors.}
Write $v=(x_1,\ldots,x_r,u,y_r,\ldots,y_1)^t$. The coordinates lie in a fixed grid $D^{-1}\Z$ for some positive integer $D$. In the row for $y_i$ only the terms $a_j^{-1}t_j$ for $j\le i$ can occur. The row for $x_i$ uses expanding terms only for $j\ge i$. Hence
\[
 |y_i|\ll \sqrt L/a_i,\qquad \|u\|\ll\sqrt L,\qquad
 |x_i|\ll a_i\sqrt L,\qquad |x_i y_i|\ll L .
\]
If $t_j$ is the first nonzero $t_i$, then $y_j$ is a nonzero diagonal multiple of $t_j/a_j$, whence $a_j\ll\sqrt L$ by the grid condition. All $a_i$ for $i\ge j$ satisfy the same bound up to a fixed factor. Earlier $t_i$ vanish, so every $x_i$ is $O(L)$, including those with $i<j$. This also holds if all $t_i$ vanish.

For each pair, $y_i=0$ allows $O(L)$ choices of $x_i$. For $0<|y_i|\ll\sqrt L$, summing $O(1+L/|y_i|)$ gives $O(L(1+\log L))$ choices. The middle block allows $O(L^{(N-2r)/2})$. Multiplying the bounds gives $O_V(L^{N/2}(1+\log L)^r)$ labels. The finitely many rational coordinate changes affect the height estimate only by a fixed factor.

For each chart $\{z:C_zv=v\}$ is a fiber of a fixed definable family with real parameter $v$. The number of its connected components is uniformly bounded in $v$ by o-minimal cell decomposition~\cite[Theorem~3.12]{Coste}. The connected images of these pieces cover $\SSS_L(V)$. Summing over the vector labels and finitely many charts proves the bound.
\end{proof}

\paragraph{A conditional degree bound.}
Suppose the fixed chart data, including the incidence relation $C_zv=v$ and the maps from flat coordinates to the bundle, are definable in a common sharply o-minimal structure. For a fixed sharp filtration the degree is then $O_V(L)$ at format $O_V(1)$. Indeed, in an integral basis Theorem~\ref{th:count} lets us impose integrality by one equation per coordinate $s$,
\[
                 \prod_{j=-\lceil cL\rceil}^{\lceil cL\rceil}(s-j)=0 ,
\]
with $c$ fixed and large enough. Intersect with the incidence relation and $Q(v,v)\le L$, use the fixed coordinate graphs, project and take a fixed finite union. The sharp axioms~\cite[Definition~1.9]{BNZ} give the stated bounds. The inequality on the square can be imposed by adjoining a real variable $t$ with $Q(v,v)+t^2=L$. This argument leaves open sharp definability of the fixed data and control of format as the variation changes.

\paragraph{Dependence on the parametrization.}
Bounds on both format and degree solely in terms of $(L,h^{3,1})$ cannot hold in a single sharp filtration for arbitrary finite covers. Take the affine sextic slice in Section~\ref{sec:cy} and the isolated self-dual pair there, with fixed square $L_0$. Choose affine coordinates with first coordinate $1$ at the Fermat point. Restrict to the Zariski open set of smooth fibers with first coordinate nonzero. Pull back by raising the first coordinate to its $d$th power. This is a connected finite \'etale cover of degree $d$, since its source is a nonempty Zariski open in $\C^*\times\C^{425}$. There are at least $d$ isolated pairs in $\SSS_{L_0}$ upstairs. Bounded format and degree in one sharp filtration would bound the number of connected components by sharp cell decomposition~\cite[Theorems~1.35--1.36]{BNZ}. The obstruction counts different lifts separately and does not apply to a fixed moduli space.

\end{document}